\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[numbers,square]{natbib}
\usepackage[hidelinks,pdfusetitle]{hyperref}

\title[Endoscopic dual group for spherical varieties]{Endoscopic dual group for spherical varieties}
\author{Rui Chen}
\email{rchen69@jhu.edu}

\hypersetup{
  pdftitle={Endoscopic dual group for spherical varieties},
  pdfkeywords={Spherical varieties, dual groups, endoscopy.}
}


\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\im}{im}
\newcommand{\dG}{\check{G}}
\newcommand{\dT}{\check{T}}
\newcommand{\dGX}{\check{G}_{X}}
\newcommand{\WX}{W_X}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\Cb}{\mathbb{C}}
\newcommand{\QQ}{\mathbb{Q}}

\begin{document}

\begin{abstract}
Let $G$ be a connected reductive group over an algebraically closed field
of characteristic $0$ and let $H$ be a reductive subgroup of $G$.
Suppose that $X=G/H$ is spherical and that $\rk X=\rk G$.
We show that the image of the spherical dual group $\dGX$ in $\dG$
is the identity component of the centralizer of a semisimple element
$s$ with $s^2\in Z(\dG)$. The proof uses Losev's description of the
little Weyl group to construct $s$ explicitly modulo the center of $\dG$.
\end{abstract}

\maketitle

\section{Introduction}

Let $G$ be a connected reductive group over an algebraically closed field
$k$ of characteristic zero. Fix a Borel subgroup $B$ and a maximal torus
$T\subset B$. For a spherical homogeneous space $X=G/H$, write
$\Xi(X)\subset X^*(T)$ for the lattice of weights of rational
$B$-eigenfunctions on $X$. By definition, $\rk X=\rk_{\ZZ}\Xi(X)$.

We use the complex dual group $\dG$ with maximal torus $\dT$ and an
adapted spherical dual map $\varphi_X\colon \dGX\to\dG$ of Knop and Schalke
\cite[Theorem~7.7]{knop2017}. We call a subgroup of $\dG$ \emph{endoscopic}
if it is the identity component of the centralizer of a semisimple
element. This is the geometric condition in untwisted endoscopy
\cite[\S~3]{arthur1989}.

\begin{theorem}\label{thm:main}
Let $H\subset G$ be reductive and suppose that $X=G/H$ is spherical
of full rank, that is, $\rk X=\rk G$. There exists a semisimple element
$s\in\dG$ such that
\begin{equation}\label{eq:main}
  \im(\varphi_X)=Z_{\dG}(s)^\circ
  \qquad\text{and}\qquad s^2\in Z(\dG).
\end{equation}
In particular, the image of the spherical dual group is endoscopic.
\end{theorem}

\begin{remark}
Let $P(X)$ stabilize the open $B$-orbit in $X$. Each simple coroot of
its standard Levi annihilates $\Xi(X)$ by \cite[Definition~5.1(ii) and
Proposition~5.4]{knop2017}. Full rank thus implies $P(X)=B$, which is the
temperedness condition used here. The theorem allows a finite kernel for $\varphi_X$ and
includes the case $\im(\varphi_X)=\dG$.
\end{remark}

The proof proceeds in three steps. In Section~\ref{sec:roots} we
recover the roots of the image from the little Weyl group.
In Section~\ref{sec:losev} we use Losev's classification to prove
Lemma~\ref{lem:triple}. In Section~\ref{sec:construction} we construct
the element $s$ and prove Theorem~\ref{thm:main}. References to
\cite{avdeev2018,knop2017,losev2010} follow the numbering in the
arXiv versions listed below.

\newpage
\section{The roots of the image}\label{sec:roots}

Set $J=\im(\varphi_X)$. The cocharacter lattice of the source torus in
the dual construction is $\Xi(X)+\ZZ\Sigma_X$, where $\Sigma_X$ denotes
the normalized spherical roots. Its inclusion in
$X^*(T)=X_*(\dT)$ has finite index by full rank. The map of tori is
therefore an isogeny onto $\dT$. After conjugation, $\dT$ is a maximal
torus of both $J$ and $\dG$. Put
\[
  \Phi=\Phi(\dG,\dT),\qquad \Psi=\Phi(J,\dT)\subseteq\Phi .
\]
Let $\WX$ be the little Weyl group of $X$. The reflections in the
spherical roots generate $\WX$ on $\Xi(X)\otimes_{\ZZ}\QQ$. Normalizing
the roots does not change those reflections. The dual root datum
and the finite central kernel of $\varphi_X$ identify this action with
that of $W(J,\dT)$ on $X_*(\dT)\otimes_{\ZZ}\QQ$
\cite[\S\S~5--7, especially Definition~7.2 and Remark~7.8]{knop2017}. Hence
\[
    \WX=W(J,\dT)\ \subseteq\ W(\dG,\dT)=W(G,T).
\]
For $\alpha\in\Phi$, write $r_\alpha$ for the corresponding reflection.
Since every reflection of $W(J,\dT)$ is a root reflection and $\Phi$
is reduced, we obtain
\begin{equation}\label{eq:reflections}
   \alpha\in\Psi\quad\Longleftrightarrow\quad r_\alpha\in\WX.
\end{equation}

To see what remains to prove, suppose that $s\in\dT$ satisfies
\eqref{eq:main}. Each root takes the value $+1$ or $-1$ on $s$, and
$\alpha(s)=+1$ precisely for $\alpha\in\Psi$. Whenever $\alpha+\beta$
is a root, the three values on $\alpha,\beta,\alpha+\beta$ have
product $+1$. Thus either one or all three roots must lie in $\Psi$.
We will use \eqref{eq:reflections} to rule out the case where none
lies in $\Psi$. Closure of $\Psi$ under root addition rules out the
case of exactly two. We then show that this parity condition suffices
to construct $s$.

\section{A consequence of Losev's classification}\label{sec:losev}

\begin{lemma}\label{lem:triple}
Under the hypotheses of Theorem~\ref{thm:main}, if
$\alpha,\beta,\alpha+\beta\in\Phi$, then at least one of the three roots
belongs to $\Psi$.
\end{lemma}

\begin{proof}
We first work over $\Cb$. The reduction from arbitrary $k$ is given
at the end of the proof. Since $H$ is reductive, $G/H$ is smooth
and affine. Let $G_i$ run through the simple normal factors of
$G_{\mathrm{der}}$, and put $H_i=G_i\cap H$. Each $H_i$ is reductive,
being a closed normal subgroup of $H$. By
\cite[Proposition~3.3.15]{losev2010}, full rank gives
\[
 \WX=\prod_i W_{G_i,G_i/H_i},
 \qquad \rk_{G_i}(G_i/H_i)=\rk G_i .
\]
Here $W_{G_i,G_i/H_i}$ denotes the Weyl group of a $G_i$-variety in
Losev's sense. The spaces $G_i/H_i$ need not themselves be spherical.
Passing from $H_i$ to $H_i^\circ$ leaves the Weyl group and rank
unchanged \cite[Corollary~3.2.2]{losev2010}. The three roots in the lemma
belong to a single irreducible factor, so it suffices to work in that
factor.

\smallskip
\noindent\emph{Reflections in rank-two planes.}
By \cite[Definition~3.3.16 and Proposition~3.3.17(1)]{losev2010}, the
Weyl group of this smooth affine variety of full rank is \emph{large}.
In other words, the plane spanned by any two nonproportional,
nonorthogonal roots contains a root whose reflection lies in the group.
This holds equally in the dual system since passing to coroots preserves
root lines, orthogonality and reflections.

\newpage
\noindent\emph{Short-root reflections.}
In a factor with two root lengths, every reflection in a short root
of the \emph{original} group belongs to $W_{G_i,G_i/H_i}$. In type
$G_2$ the whole Weyl group occurs. We spell out this consequence of
\cite[Theorem~5.1.2 and Table~5.1]{losev2010}. The homogeneous space
corresponds to the triple $(\mathfrak g_i,\mathfrak h_i,0)$. Thus the
fiber $V/V^{\mathfrak h'}$ in that theorem is zero for every candidate
ideal $\mathfrak h'\subseteq\mathfrak h_i$. Only rows with zero fiber can occur. If none applies, the theorem
gives the full Weyl group. The following calculations use the standard
orthonormal coordinates $e_j$ of the table. We use $C_2$ for the
isomorphic types $B_2$ and $C_2$.

\begin{itemize}
\item[$\bullet$] \emph{Type $B_n$.} Rows 9, 18 and 23 use the generators of rows
9, 13 and 20, respectively. In row 9 the reflections in $e_i-e_{i+2}$
permute indices of each parity, with sign changes at $n-1$ and $n$.
In row 13 the permutation blocks are $\{1,2,4\}$ and $\{3\}$, with
sign changes at $4$ and $3$. In row 20 the blocks are $\{1,2,3,4\}$
and $\{5\}$, with sign changes at $4$ and $5$. Conjugation supplies
every coordinate sign change, hence every short-root reflection.
\item[$\bullet$] \emph{Type $C_n$.} In row 25 the zero-fiber condition is $2k=n$
in the notation of the table. The reflections in $e_i-e_{i+1}$ and
$e_{n-1}+e_n$ generate $W(D_n)$, which contains the reflections in
all short roots $\pm e_i\pm e_j$ with $i\ne j$.
\item[$\bullet$] \emph{Type $F_4$.} Row 31 refers to row 29. Its generators are
the reflections in $e_3,e_4,e_2-e_4$ and
$u=(e_1+e_2-e_3-e_4)/2$. The first three give sign changes in
coordinates $2,3,4$. Conjugating $r_u$ thus gives the reflections
in all half-sum roots. Finally the reflection in
$(e_1-e_2-e_3-e_4)/2$ sends $(e_1+e_2+e_3+e_4)/2$ to $e_1$.
This accounts for all short roots.
\item[$\bullet$] \emph{Type $G_2$.} The only entry, row 28, has nonzero fiber.
Thus the whole Weyl group occurs.
\end{itemize}

\noindent\emph{The rank-two argument.}
Passing to coroots interchanges the two root lengths.
By \eqref{eq:reflections}, the calculation above puts all \emph{long dual
roots} in $\Psi$ in each factor with two root lengths, and settles type
$G_2$. In every other type the plane spanned by $\alpha,\beta$ cuts out
a root system of type $A_2$ or $B_2$, since $\alpha+\beta$ is a root.
In type $A_2$ the only root lines are those of
$\alpha,\beta,\alpha+\beta$. Largeness and
\eqref{eq:reflections} give the assertion. In type $B_2$ one of the
three roots must be long, since the sum of two short roots cannot
be short. Hence this triple also meets $\Psi$.

\smallskip
\noindent\emph{Extension of the ground field.}
Descend the groups, the inclusion and the chosen Borel pair to a
finitely generated subfield of $k$ over $\QQ$, and embed its algebraic
closure into $\Cb$. Sphericity is preserved and detected by scalar
extension, since it is equivalent to the existence of a $B$-orbit of
dimension $\dim X$. The weight lattice and the spherical root rays of
an affine spherical variety are unchanged by algebraically closed
field extension. Indeed, the lattice is generated by the highest weights
of the coordinate ring. The rays are the extremal rays of the cone
generated by $\lambda+\mu-\nu$ whenever the product of the summands
of weights $\lambda,\mu$ has nonzero projection to the summand of
weight $\nu$ \cite[\S~3.1, Remark~5.2 and Proposition~5.3(b)]{avdeev2018}.
Both the highest weights and these nonvanishing conditions are
preserved by scalar extension. Thus the reflection group and
\eqref{eq:reflections} are the same over $k$ and $\Cb$.
\end{proof}

\newpage
\section{Construction of the endoscopic element}\label{sec:construction}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The set $\Psi$ is closed under negation and under addition whenever
the sum is a root of $\Phi$. Indeed, for $\alpha,\beta\in\Psi$ with
$\alpha+\beta\in\Phi$, the bracket of the two ambient root spaces is
the entire $\alpha+\beta$ root space and lies in $\operatorname{Lie}(J)$.
Thus if two of $\alpha,\beta,\alpha+\beta$ belong to $\Psi$, so does the
third. By Lemma~\ref{lem:triple}, exactly one or all three belong to
$\Psi$. Consequently the function
\[
 \varepsilon(\alpha)=
 \begin{cases}
  +1 & \alpha\in\Psi,\\
  -1 & \alpha\in\Phi\setminus\Psi
 \end{cases}
 \qquad\text{satisfies}\qquad
 \varepsilon(\alpha+\beta)=\varepsilon(\alpha)\varepsilon(\beta)
\]
whenever $\alpha,\beta,\alpha+\beta\in\Phi$.

Choose a simple system $\Delta$ in $\Phi$. The values on $\Delta$
determine a character $\chi:\ZZ\Phi\to\{\pm1\}$ since $\Delta$ is a
basis of the root lattice. Every nonsimple positive root is the sum
of a simple root and a positive root of smaller height. Induction
gives $\chi(\alpha)=\varepsilon(\alpha)$ for every positive root.
The same holds for negative roots by invariance of the signs under
negation.

Since $\ZZ\Phi=X^*(\dT/Z(\dG))$, the character $\chi$ determines a point
$\bar s\in\dT/Z(\dG)$ with $\bar s^2=1$. Explicitly, let
$\omega_\delta^\vee$ be the fundamental coweight of the adjoint group
dual to $\delta\in\Delta$. Then
\[
  \bar s=\prod_{\substack{\delta\in\Delta\\r_\delta\notin\WX}}
                 \omega_\delta^\vee(-1).
\]
Indeed, by \eqref{eq:reflections}, a simple root takes the value $-1$
on this product exactly when it lies outside $\Psi$. Lift $\bar s$
to any $s\in\dT$. Then $s^2\in Z(\dG)$ and
\[
 \Phi\bigl(Z_{\dG}(s)^\circ,\dT\bigr)
   =\{\alpha\in\Phi:\alpha(s)=1\}
   =\{\alpha\in\Phi:\chi(\alpha)=1\}=\Psi .
\]
The connected reductive groups $J$ and $Z_{\dG}(s)^\circ$ are generated
by the same maximal torus and the same root subgroups of $\dG$.
Hence they coincide. Undoing the initial conjugation of $J$ and
applying the same conjugation to $s$ gives \eqref{eq:main} for the
original image.
\end{proof}

\section*{Declaration of generative AI use}

OpenAI Codex was used to develop the proof, draft the manuscript,
check references and prepare the \LaTeX{} source.

\end{document}